\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype,xcolor}
\definecolor{navy}{RGB}{15,54,104}
\usepackage[colorlinks=true,allcolors=navy,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Small deficiencies of entire functions near the maximal deficiency sum},pdfauthor={Christopher D. Long}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem*{remark}{Remark}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}
\newcommand{\dist}{\operatorname{dist}}
\renewcommand{\Re}{\operatorname{Re}}\renewcommand{\Im}{\operatorname{Im}}
\title{Small deficiencies of entire functions near the maximal deficiency sum}
\author{Christopher D. Long}
\date{24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For an entire function of finite order and fixed lower order $\lambda$, suppose the sum of its Nevanlinna deficiencies is sufficiently close to two. We prove that $\lambda$ is a positive integer $q$ and that the complete list of positive finite deficiencies is arbitrarily close to a partition of unity into positive multiples of $1/q$. In particular there are no additional small deficiencies, answering Hayman and Lingham's Problem~1.5. The main estimate bounds the one-dimensional Hausdorff content of a common open level set for a sequence of subharmonic functions converging locally in $L^1$ to a harmonic function with nonvanishing gradient. The argument combines a stopping rule for truncated Cauchy transforms with a weak type estimate on a Lipschitz graph.
\end{abstract}

\section{Result}
Write $T(r)=T(r,f)$, and let $m(r,g)$ denote the circular mean of $\log^+|g|$. For a finite target $a$ put $m(r,a;f)=m(r,1/(f-a))$, abbreviated to $m(r,a)$ when the function is clear. Write $N(r,1/g)$ for the integrated zero count of $g$. Then $\delta(a,f)=\liminf_{r\to\infty}m(r,a;f)/T(r)$, and $\delta(\infty,f)=1$ for a nonconstant entire function. We use the conventions of \cite[Chs.~1, 3, 4]{GO}. The order $\rho$ and lower order $\lambda$ are the upper and lower limits of $\log T(r)/\log r$.

\begin{theorem}\label{main}
For every $\lambda\in[0,\infty)$ and $\eta>0$ there is $\varepsilon=\varepsilon(\lambda,\eta)>0$ with the following property. Let $f$ be a non-constant entire function of finite order and lower order $\lambda$ with $\sum_{a\in\C\cup\{\infty\}}\delta(a,f)>2-\varepsilon$. Then $\lambda=q$ is a positive integer, $f$ has finitely many finite deficient values $a_1,\dots,a_p$, $1\le p\le q$, and there are positive integers $m_1,\dots,m_p$ with $\sum m_i=q$ and $|\delta(a_i,f)-m_i/q|<\eta$ for all $i$.
\end{theorem}

For fixed $\lambda$ outside the positive integers, the conclusion means that a positive gap from $2$ exists. For a positive integer $q=\lambda$, taking $\eta<1/(2q)$ shows that every positive finite deficiency exceeds $1/(2q)$. The threshold may depend on $\lambda$ and $\eta$.

As discussed in \cite[Problem~1.5]{HL}, Edrei and Fuchs \cite{EF1,EF2} obtained a finite collection of large deficiencies accounting for nearly the full sum. In particular, \cite[Theorem~3 and \S12, pp.~287--291]{EF2} selects finite asymptotic values and estimates the contribution from the remaining deficient values. The question in \cite[Problem~1.5]{HL} is whether this remainder can be positive. We show that it vanishes. 
Eremenko \cite[Problem~2]{Er} formulated a related square problem. Uyar \cite[Theorems~1 and~2 and \S5]{U} solved it and gave a quantitative bound for the projection of the secondary components. His proof uses a maximal Cauchy transform on a Lipschitz envelope. He explicitly leaves the connection to the deficiency problem untreated. The function $\log|f'|$ has logarithmic singularities at the zeros of $f'$, so uniform approximation on the whole square is unavailable here. We work with local $L^1$ convergence, select separated centers at scales determined by the transform, and estimate Hausdorff content before projection.

\medskip
\noindent\textbf{Idea.} Along a sequence approaching equality we rescale $\log|f'|$ at P\'olya peaks and obtain a harmonic limit with $q$ negative sectors. Each deficient value forces $f$ to approach it where the derivative is small on every circle of a fixed annulus. We flatten the sublevel components missing all the sector cores. On each flattened component the logarithmic potential of a small measure must cancel a nonzero harmonic gradient. A stopping argument places selected centers on a Lipschitz graph. A weak type estimate for the maximal Cauchy transform bounds the sum of their covering radii. This leaves a circle where only the main components can account for deficient values.

\section{A bound for open sets of constancy}

For $E\subset\C$ let $\mathcal H^1_\infty(E)$ denote the infimum of the sums of diameters of countable covers of $E$. This content bounds the outer length of the image of $E$ under any real-valued $1$-Lipschitz map.

\begin{lemma}\label{key}
Let $u_n\to h$ in $L^1_{\rm loc}(\Omega)$, where $u_n$ are subharmonic on a plane domain $\Omega$ and $h$ is harmonic. Suppose $K\subset U\Subset\Omega$, with $K$ compact, $U$ open and $\nabla h\ne0$ on $K$. If $u_n$ equals a single real constant $s_n$ on an open set $S_n\subset\Omega$, then for all sufficiently large $n$,
\[
 \mathcal H^1_\infty(S_n\cap K)\le C_{h,K,U}\,\mu_n(U)=o(1),
 \qquad \mu_n=(2\pi)^{-1}\Delta u_n .
\]
There is no restriction on the sequence $s_n$.
\end{lemma}

\begin{proof}
\noindent\textbf{1. Local coordinates.}
Testing with a smooth compactly supported majorant of $\mathbf1_{\overline U}$ shows that $\mu_n(U)\to0$. Write $\mu=\mu_n|_U$ and
\[
 p(z)=\int\log|z-\xi|\,d\mu(\xi),\qquad u_n=H+p\quad\text{in }U.
\]
Indeed $\Delta p=2\pi\mu$ in distributions, so Weyl's lemma gives a harmonic $H=H_n$ and the subharmonic representatives agree pointwise. Local integrability of the logarithm gives $\|p\|_{L^1(U)}=O_U(\|\mu\|)$, so interior estimates give $H\to h$ in $C^1_{\rm loc}(U)$. Cover $K$ by finitely many disks $B\Subset U$ so small that in suitable rotated coordinates on each, for some $a>0$ independent of $n$,
\begin{equation}\label{dir}
 |\nabla H-(0,a)|\le a/32 \quad\text{on } B
\end{equation}
for large $n$. Indeed, take the reference vector to be the gradient of $h$ at the center. Work in one disk and put $\theta=a/32$, $c=a/2048$.

\smallskip\noindent\textbf{2. Linear growth at the retained points.}
Discard from $S_n\cap B$ each $z$ for which some disk $B(z,r)$ has mass greater than $cr$. Its radius is at most $\|\mu\|/c$. By the $5r$ covering lemma, the discarded set is covered by fivefold enlargements of pairwise disjoint such disks. Its content is at most $10\|\mu\|/c$. At every remaining point $z$,
\begin{equation}\label{growth}
 \mu(\overline B(z,r))\le cr,\qquad
 \int_{|\xi-z|>r}\frac{d\mu(\xi)}{|\xi-z|^2}\le\frac{4c}{r}
 \quad(r>0).
\end{equation}
The first estimate follows by decreasing open radii, the second by summing dyadic annuli.

\smallskip\noindent\textbf{3. Stopping radii.}
Write $2\partial v=v_x-iv_y$ and
\[
 T_t\mu(z)=\int_{|z-\xi|>t}\frac{d\mu(\xi)}{z-\xi},
 \qquad T_*\mu(z)=\sup_{t>0}|T_t\mu(z)|.
\]
At every retained point $z$, $u_n$ is constant in a neighborhood, so $\mu$ vanishes there and for all sufficiently small $t$ we have
$T_t\mu(z)=-2\partial H(z)$. In particular
\[
 0<\rho(z)=\sup\{t>0:|T_t\mu(z)|\ge\theta\}\le\|\mu\|/\theta.
\]
No attainment of the supremum is assumed.

\smallskip\noindent\textbf{4. Flatness at separated points.}
Take retained points $z,w$ with $d=|z-w|\ge\rho(z)$. Split the potential at the \emph{closed} disk $D=\overline B(z,2d)$. For $v=z,w$, layer cake and \eqref{growth} give
\[
 0\le\int_D\log\frac{3d}{|v-\xi|}\,d\mu(\xi)
 \le\int_0^{3d}\frac{\mu(B(v,t))}{t}\,dt\le3cd .
\]
For $\xi\notin D$, put $b=(z-w)/(z-\xi)$. Since $|b|<1/2$, the difference $\log|z-\xi|-\log|w-\xi|$ differs from $\Re b$ by at most $|b|^2$. Thus
\[
 |p(z)-p(w)|\le 6cd+d|T_{2d}\mu(z)|+2cd
 \le(\theta+8c)d .
\]
Here $2d>\rho(z)$ even in the equality case. Since $u_n(z)=u_n(w)$, integration along the segment in $B$ and \eqref{dir} give
\[
 a|\Im(z-w)|\le (a/32+\theta+8c)d<a d/8 .
\]
Consequently $|\Im(z-w)|\le|\Re(z-w)|/4$.

\smallskip\noindent\textbf{5. From centers to arcs.}
Apply the $5r$ covering lemma to the stopping disks. Select disjoint disks $B(z_i,\rho_i)$, $\rho_i=\rho(z_i)$, whose fivefold enlargements cover the retained set. Only these selected centers need to lie on one graph. Indeed $|z_i-z_j|\ge\rho_i+\rho_j$ for $i\ne j$, so Step 4 permits a $1/4$-Lipschitz extension of their ordinates to all of $\R$. Let $\Gamma$ be its graph.

Choose $t_i\in(\rho_i/2,\rho_i]$ with $|T_{t_i}\mu(z_i)|\ge\theta$. If $|w-z_i|\le\rho_i/8$, the symmetric difference between the two truncation domains at $w,z_i$ is contained in $B(z_i,2\rho_i)$. The kernel actually integrated there has modulus at most $2/\rho_i$, giving a contribution at most $4c$. On the common part $|w-\xi|\ge3|z_i-\xi|/4$, so the contribution to the difference is at most
\[
 \frac{4}{3}\frac{\rho_i}{8}
 \int_{|z_i-\xi|>\rho_i/2}\frac{d\mu(\xi)}{|z_i-\xi|^2}
 \le \frac{4c}{3}.
\]
Since $4c+4c/3<\theta/2$, we have $T_*\mu>\theta/2$ throughout each $\Gamma\cap B(z_i,\rho_i/8)$. These graph portions are disjoint and each has length at least $\rho_i/8$, by projecting onto the horizontal axis.

The required weak type estimate is for an arbitrary finite measure in the plane. It follows from \cite[Theorem 3 in the preprint]{NTV} with output measure a fixed multiple of arclength on $\Gamma$ satisfying the linear growth normalization, using the uniform $L^2$ bound of \cite{CMM}. Equivalently, \cite[Theorem 1.4 in the preprint]{Mas} applies to both real components of the Cauchy kernel since the slope is below one and variation dominates the maximal truncation by taking the other radius to infinity. The convention of including or excluding the truncating circle gives the same supremum by one-sided limits. Hence
\[
 \tfrac18\sum_i\rho_i\le
 \mathcal H^1\{w\in\Gamma:T_*\mu(w)>\theta/2\}
 \le C\|\mu\|/\theta .
\]
The fivefold cover costs $10\sum_i\rho_i$ in content. Adding the discarded set and summing over the fixed finite cover proves the assertion.
\end{proof}

\begin{corollary}\label{rad}
If $h(z)=\pi\Re(e^{i\alpha}z^q)$, $q\ge1$ an integer, and $\Omega$ contains $1\le |z|\le2$, then under the convergence and constancy hypotheses of Lemma~\ref{key}, the radii in $[1,2]$ meeting $S_n$ have outer length $o(1)$.
\end{corollary}
\begin{proof}
On the closed annulus $|\nabla h|=\pi q|z|^{q-1}>0$. Apply the lemma with the map $z\mapsto |z|$.
\end{proof}

\section{Rescaling}
Suppose Theorem \ref{main} fails for some $\lambda,\eta$. Then there are entire $f_n$ of finite order and lower order $\lambda$, violating the conclusion, with $\sum_{a\in\C}\delta(a,f_n)>1-1/n$. They are transcendental, since a non-constant polynomial has no finite deficient value. For each $n$ we shall choose a large radius $R_n$. Its size may depend on $n$, $f_n$ and all the data already fixed for that $n$.

\smallskip\noindent\textbf{Few zeros of $f_n'$.} Pick finitely many distinct finite $a_j$ with $\sum_j\delta(a_j,f_n)>1-2/n$. At most one distance $|f_n-a_j|$ can be less than half the minimum separation (use $1$ for a singleton). Thus almost everywhere on each circle
\[
 \sum_j\log^+\frac1{|f_n-a_j|}
 \le \log^+\frac1{|f_n'|}+
 \sum_j\log^+\left|\frac{f_n'}{f_n-a_j}\right|+O_n(1).
\]
The finite-order logarithmic derivative lemma \cite[Ch.~3, \S1, Theorem~1.3]{GO} gives $m(r,f_n'/(f_n-a))=O_{n,a}(\log r)$ for all large $r$ without an exceptional set. Since $T(r,f_n)/\log r\to\infty$, for all sufficiently large $r$
\begin{equation}\label{lower}
m(r,1/f_n')\ \ge\ \sum_j m(r,a_j)-O(\log r)\ \ge\ (1-3/n)\,T(r,f_n),
\end{equation}
and, since $T(r,f_n')\le T(r,f_n)+O(\log r)$,
\begin{equation}\label{fewzeros}
N(r,1/f_n')=T(r,f'_n)-m(r,1/f_n')+O(1)\le(4/n)\,T(r,f_n).
\end{equation}
All radius thresholds here and below may be increased separately for each $n$.

\smallskip\noindent\textbf{Peaks.} We recall the elementary selection argument for P\'olya peaks. For any $\beta\in[\lambda,\rho]$, put $g(x)=\log T(e^x)-\beta x$ for $x$ large. Given $\gamma,M>0$, there are arbitrarily large $x$ with
\[
 g(y)\le g(x)+\gamma |x-y|\qquad (|y-x|\le M).
\]
Indeed, fix a sufficiently large left endpoint $A$. Choose $b\gg A+M$ with $g(b)\ge-\gamma b/4$ and then $D\gg b+M$ with $g(D)\le\gamma D/4$, using the upper and lower limits. Maximize $g(y)-\gamma|y-b|$ on $[A,D]$. The left strip of width $M$ is excluded by comparison with $b$ for large $b$. On the right strip $g(y)\le g(D)+\beta M$ by monotonicity of $T$, so that strip is also excluded for large $D$. The maximum point works by the triangle inequality. Taking $\beta=\lambda$, $M=\log n$ and $\gamma M=\log(1+1/n)$, choose arbitrarily large $R_n$ with
\begin{equation}\label{peak}
T(tR_n,f_n)\le(1+1/n)\,t^\lambda\,T(R_n,f_n),\qquad 1/n\le t\le n .
\end{equation}
Put $N_n=T(R_n,f_n)$ and $\varphi_n(z)=N_n^{-1}\log|f_n'(R_nz)|$. Choose $R_n$ so large that the above estimates hold throughout the peak window and all fixed logarithmic errors, including the Jensen constant for the first nonzero Taylor coefficient of $f_n'$, divided by $N_n$ are $o(1)$.

\smallskip\noindent\textbf{Limit.} Write $\langle v\rangle_t$ for the angular mean on $|z|=t$. Uniformly for $t$ in compact subintervals of $(0,\infty)$, \eqref{peak}, Jensen's formula and \eqref{fewzeros} give
\[
 \langle\varphi_n^+\rangle_t\le t^\lambda+o(1),\qquad
 \langle\varphi_n\rangle_t=N(tR_n,1/f_n')/N_n+o(1)=o(1).
\]
Also $\langle\varphi_n^+\rangle_t\ge1-o(1)$ for $t\ge1$ on these intervals by \eqref{lower} and monotonicity of $T$. For any fixed $t>0$ the normalized zero mass in $|z|\le t$ is at most $N(2tR_n,1/f_n')/(N_n\log 2)=o(1)$. This includes the zero at the origin, if present, since $tR_n\ge1$ eventually.

On each fixed disk $|z|<L$, $L>1$, separate off the logarithmic potential of this restricted zero measure as in Lemma~\ref{key}. Its $L^1$ norm tends to zero. On each circle $0<t<L$ the mean of the absolute value of the potential is at most the mass times $2\log(2L)-\log t$, by the circle mean formula for $\log|z-\xi|$. The mean absolute value of the harmonic remainder on $|z|=L/2$ is therefore bounded, using $|v|=2v^+-v$. This bounds the harmonic remainder on $|z|\le L/3$ by the Poisson formula. Interior estimates and diagonal extraction as $L$ increases yield a harmonic limit $\varphi$ in $L^1_{\rm loc}(\C)$. The same potential bound gives angular $L^1$ convergence on every fixed circle, uniformly in radius on compact subintervals of $(0,\infty)$.

Thus $\varphi(0)=0$, $\langle\varphi^+\rangle_t\le t^\lambda$ for every $t>0$, and $\langle\varphi^+\rangle_1=1$.

Since $\langle|\varphi|\rangle_t=2\langle\varphi^+\rangle_t$, the coefficient of $z^m$, $m\ge1$, in an entire function with real part $\varphi$ is $O(t^{\lambda-m})$ for all $t>0$ by Fourier integration. Taking $t$ to zero and infinity leaves only $m=\lambda$. The normalization at $1$ forces $\lambda=q$ to be a positive integer and gives
\[\varphi(z)=h(z)=\pi\Re(e^{i\alpha}z^q)\quad\text{for some real }\alpha .\]

\section{Components where the derivative is small}
By Section 3 we may assume that $\lambda=q$ is a positive integer. We now choose $R_n$ afresh, subject to \eqref{peak} and to finitely many further largeness conditions for each $n$; the limit $\varphi_n\to h$ is obtained as before, with a possibly different phase.

Let $B_n$ be a finite set of finite deficient values of $f_n$. If $f_n$ has more than $q$ finite deficient values, let $B_n$ consist of $q+1$ of them. Otherwise let $B_n$ be the set of all of them. Let $\delta_n=\min_{b\in B_n}\delta(b,f_n)/2>0$, and
\[\kappa_n=\min(\delta_n/4,\,1/n),\qquad \eta_n=\kappa_n/4 .\]
These numbers depend on $f_n$ only, and are fixed \emph{before} $R_n$ is chosen. Let $G=\{\frac12<|z|<3\}$.

\smallskip\noindent\textbf{(A) A level with short boundary.} We have $\|\nabla\varphi_n\|_{L^1(G)}\le C$. Indeed, decompose on $|z|<4$ into a harmonic part and the logarithmic potential of the restricted Riesz measure, whose mass tends to zero as above. The gradients of the harmonic parts are uniformly bounded on $\overline G$ by interior estimates. The potential gradients have $L^1(G)$ norm bounded by the mass times $\sup_{|\xi|\le4}\int_G |z-\xi|^{-1}\,dA(z)<\infty$.

The finite level band $[-\eta_n,-\eta_n/2]$ on $\overline G$ stays away from all logarithmic poles for each $n$. By the coarea formula \cite[\S3.2]{Fed} and Sard's theorem choose a regular value $s_n\in(-\eta_n,-\eta_n/2)$, regular also for the boundary restriction, with level length in $G$ at most $4C/\eta_n$. The level in $\overline G$ is a compact smooth one-manifold transverse to the boundary, with finitely many components. The components $Q$ of $\{\varphi_n<s_n\}\cap G$ therefore have boundaries made of finitely many disjoint piecewise smooth Jordan curves, of total length per component at most $C'/\eta_n$ including boundary arcs of $G$.

\emph{Any two points of $Q$ are joined in $\overline Q$ by a path of length at most $C''/\eta_n$.} Follow the straight segment. When it first meets a boundary curve $\beta$, go along $\beta$ to the last point of the segment on $\beta$ and continue. After that point the segment is again on the same side of $\beta$ as $Q$. Distinct boundary curves are disjoint, so the detour lies in $\overline Q$ and each curve is used at most once. The total length is at most the original segment length plus the boundary length.

On $\overline Q$ we have $|f_n'(R_nz)|\le e^{s_nN_n}\le e^{-\eta_nN_n/2}$, so for $z,w\in Q$
\begin{equation}\label{const}
|f_n(R_nz)-f_n(R_nw)|\le R_n\,(C''/\eta_n)\,e^{-\eta_nN_n/2}=o(1),
\end{equation}
where we choose $R_n$ as follows. Put $d_n=\min(\{1\}\cup\{|b-b'|:b,b'\in B_n,\ b\ne b'\})$. Require
\[
 \frac{R_n}{\eta_n}e^{-\eta_n N_n/2}+2e^{-\kappa_nN_n}<d_n/n .
\]
This is possible before the uniform constant $C''$ is known, since $N_n/\log R_n$ tends to infinity for each fixed function. Likewise take all logarithmic derivative errors for $B_n$ on $[R_n,2R_n]$ smaller than $\kappa_n N_n/n$, and require $m(t,b)\ge \max(\delta_n,\delta(b,f_n)-1/n)T(t,f_n)$ throughout this range.

Say that $Q$ \emph{serves} $b\in B_n$ if $|f_n(R_nz)-b|\le e^{-\kappa_nN_n}$ for some $z\in Q$. By \eqref{const} and the triangle inequality, for large $n$ \emph{each component serves at most one $b\in B_n$.}

\smallskip\noindent\textbf{(B) Every circle contains served points.} \emph{Let $b\in B_n$ and $r\in[1,2]$. There is $z$ with $|z|=r$ lying in a component that serves $b$.} Since $m(rR_n,b)\ge\delta_nT(rR_n,f_n)\ge\delta_nN_n$, the set $A$ of $\theta$ with $\log\frac1{|f_n(R_nre^{i\theta})-b|}\ge\kappa_nN_n$ satisfies
\[\frac1{2\pi}\int_A\log\frac1{|f_n-b|}\,d\theta\ge(\delta_n-\kappa_n)N_n\ge3\kappa_nN_n .\]
If $\varphi_n(re^{i\theta})>-\kappa_n/2$ on all of $A$, then on $A$
\[\log\Big|\frac{f_n'}{f_n-b}\Big|\ge\log\frac1{|f_n-b|}-\frac{\kappa_nN_n}2\ge\frac12\log\frac1{|f_n-b|},\]
so $m(rR_n,f_n'/(f_n-b))\ge\frac32\kappa_nN_n$. This contradicts the bound $O(\log R_n)$ when $R_n$ is large. Hence some $\theta\in A$ has $\varphi_n(re^{i\theta})\le-\kappa_n/2=-2\eta_n<s_n$, as required.

\smallskip\noindent\textbf{(C) Main and extra components.} Let $D_1,\dots,D_q$ be the sectors of $\{h<0\}$. For small $\sigma>0$ let $K_j^\sigma=\{z\in D_j:h(z)\le-\sigma,\ \frac12+\sigma\le|z|\le3-\sigma\}$, a connected compact set. Each radial slice at fixed modulus is a closed angular interval about the sector bisector when nonempty, and the admissible moduli form an interval. The bound $\limsup_n\sup_{K}(\varphi_n-h)\le0$ on each compact $K$ follows by applying the disk submean inequality to $\varphi_n-h$ with a common radius and using local $L^1$ convergence. Since $s_n\to0$, for fixed $\sigma$ and all $n\ge n(\sigma)$ we have $\varphi_n<s_n$ on every $K_j^\sigma$. Hence there are $\sigma_n\to0$ such that, for all large $n$, this holds with $\sigma=\sigma_n$. Write $K_j=K_j^{\sigma_n}$. The components containing some $K_j$ are called \emph{main}; there are at most $q$ of them. The others are \emph{extra}, and $E_n$ denotes their union.

\smallskip\noindent\textbf{(D) Extra components do not meet every circle.} Define $u_n=s_n$ on $E_n$ and $u_n=\varphi_n$ on $G\setminus E_n$. Then $u_n\ge\varphi_n$, and $u_n$ is subharmonic. The sub-mean value property is clear at points of the open set $E_n$. At a point outside $E_n$ we have $u_n=\varphi_n$, and it follows from $u_n\ge\varphi_n$. (Also $u_n$ is upper semicontinuous, since $\varphi_n=s_n$ on $\partial E_n\cap G$.) Points of $E_n$ lie outside $\bigcup K_j$, so there either $h>-\sigma_n$ or $\dist(z,\partial G)\le\sigma_n$. Hence
\begin{equation}\label{extra}
0\le\int_G(u_n-\varphi_n)\le\int_{E_n}\varphi_n^-\le\int_G|\varphi_n-h|+\int_{E_n}h^-\le o(1)+C\sigma_n\to0 .
\end{equation}
So $u_n\to h$ in $L^1(G)$, $s_n\to0$, and $u_n\equiv s_n$ on the open set $E_n$. By Corollary \ref{rad}, for large $n$ there is $r\in[1,2]$ with $\{|z|=r\}\cap E_n=\emptyset$.

\section{End of the proof}
\noindent\textbf{Number of deficient values.} By (B) and (D), for large $n$ each $b\in B_n$ is served by at least one \emph{main} component. By (A) distinct $b$ are served by distinct components, and there are at most $q$ main components. So $|B_n|\le q$. By the choice of $B_n$, $f_n$ has at most $q$ finite deficient values and $B_n$ contains all of them.

\smallskip\noindent\textbf{Size of the deficiencies.} For $b\in B_n$ let $m_b\ge1$ be the number of indices $j$ such that the main component containing $K_j$ serves $b$. Then $\sum_bm_b\le q$. Let $1\le r\le2$. With $A$ as in (B),
\[\log\frac1{|f_n-b|}\le N_n\varphi_n^-+\log^+\Big|\frac{f_n'}{f_n-b}\Big|\quad\text{on }A .\]
Points of $A$ with $\varphi_n<s_n$ lie in components serving $b$; at the others $\varphi_n^-\le\eta_n$. Off $A$ the left side is at most $\kappa_nN_n$.
Write $U_b$ for the union of all components serving $b$. We obtain
\begin{align*}
 (\delta(b,f_n)-1/n)N_n &\le m(rR_n,b)\\
 &\le \frac{N_n}{2\pi}\int_{\{\theta:\,re^{i\theta}\in U_b\}}\varphi_n^-\,d\theta
 +(\kappa_n+\eta_n)N_n+o(N_n).
\end{align*}
Take $r=1$ in this estimate. The angular $L^1$ convergence from Section~3 implies that the integral differs by $o(1)$ from the integral with $h^-$ in place of $\varphi_n^-$. Outside the cores on the unit circle $h^-\le\sigma_n$, and $U_b$ contains exactly $m_b$ whole cores and misses all the others. Each sector contributes
\[
 \frac1{2\pi}\int_{\{\theta:e^{i\theta}\in D_j\}} h^-(e^{i\theta})\,d\theta=\frac1q.
\]
It follows that $\delta(b,f_n)\le m_b/q+o(1)$ uniformly over $b\in B_n$.
Summing, $1-\frac1n<\sum_b\delta(b,f_n)\le\frac1q\sum_bm_b+o(1)$ with $\sum_b m_b\le q$ an integer. So $\sum_bm_b=q$ for large $n$, and then $\delta(b,f_n)\ge m_b/q-o(1)$ for each $b$. Thus $f_n$ satisfies the conclusion of Theorem \ref{main} for large $n$, a contradiction.\qed

\begin{remark}
The argument is by compactness and gives no explicit $\varepsilon(\lambda,\eta)$. The threshold is independent of the smallest deficiency under consideration because we choose $R_n$ after $\delta_n$. Some hypothesis on the sum is needed, since for every $\rho>\frac12$ there are entire functions of order $\rho$ with infinitely many deficient values (Arakelyan, see \cite[Problem 1.6]{HL}).
\end{remark}

\section{Consequences}

\begin{corollary}\label{uniform}
Given $L<\infty$ and $\eta>0$, the threshold can be chosen uniformly for entire functions of finite order with $\lambda\le L$ if the conclusion $\lambda=q$ is replaced by
\[
 |\lambda-q|<\eta,\qquad |\rho-q|<\eta
\]
for a positive integer $q$. The same count and partition conclusions hold for this $q$.
\end{corollary}
\begin{proof}
Suppose a sequence violates this statement with deficiency sums tending to $2$. Pass to a subsequence with $\lambda_n\to\lambda_*$. In Section~3 one may replace the peak exponents by any bounded $\beta_n\in[\lambda_n,\rho_n]$ converging to $\beta_*$. Indeed, $t^{\beta_n}\to t^{\beta_*}$ locally uniformly on $(0,\infty)$ and no other step of the limit argument uses the exponent. Taking $\beta_n=\lambda_n$ forces $\lambda_*=q$ a positive integer. If $\rho_n$ fails to converge to $q$, pass to a subsequence with $\rho_n\ge q+b$ for some fixed $0<b<1$. Taking $\beta_n=q+b$ now forces a noninteger to be an integer. Thus $\rho_n\to q$. Sections~4 and 5 with peaks of exponents $\lambda_n$ give the same count and partition, a contradiction.
\end{proof}

\begin{corollary}
Fix a positive integer $q$. For entire functions of finite order and lower order $q$, every finite deficient value is asymptotic once the deficiency sum is sufficiently close to $2$.
\end{corollary}
\begin{proof}
Use Theorem~\ref{main} with $\eta<1/(2q)$. By \cite[Theorem~3]{EF2}, after decreasing $\varepsilon$, there is a finite collection of finite asymptotic values whose deficiencies sum to more than $1-1/(2q)$. The sum of all finite deficiencies is at most $1$, so no deficient value can lie outside this collection.
\end{proof}

\begin{corollary}[Content estimate for the square]\label{square}
Let $v_n$ be subharmonic on $|\Re z|,|\Im z|<1$ and converge uniformly there to $\Re z$. Let $D_n^*$ be the component of $\{v_n<0\}$ containing $-1/2$ for large $n$. Write $E_n=\{v_n<0\}\setminus D_n^*$ and $e_n=\sup|v_n-\Re z|$. Then
\[
  \mathcal H^1_\infty(E_n)=O\big(e_n\log(1/e_n)\big)
\]
with the right side interpreted as zero for $e_n=0$. Projection gives Uyar's bound \cite[\S5]{U} and hence his negative answer to \cite[Problem~2]{Er}.
\end{corollary}
\begin{proof}
Suppress $n$ and suppose $0<e<1/4$. The connected strip $\Re z<-e$ in the square lies in $D^*$, so $E$ lies in $|\Re z|\le e$. Raise $v$ to zero on $E$, obtaining $w$. This preserves subharmonicity by pasting, since each interior boundary point of the union has $v\ge0$. Also $|w-\Re z|\le e$.

On the disk $|\zeta|<2/3$, if $W$ is subharmonic and $|W-\Re\zeta|\le t$, the content of any open set of constancy at a single level, restricted to $K=[-1/4,1/4]^2$, is at most $Ct$ for sufficiently small $t$. Indeed, a smooth cutoff equal to one on $|\zeta|\le1/2$ bounds the Riesz mass there by $C't$ by integration against $W-\Re\zeta$. Lemma~\ref{key} with $U=\{|\zeta|<1/2\}$ applies uniformly, since otherwise a sequence with $t\downarrow0$ would contradict that lemma.

For $d=2^{-j}$, $j\ge0$, take the two bands $d/2\le1-|\Im z|\le d$. For each sign put $z_0=\pm i(1-3d/4)$ and $W(\zeta)=w(z_0+d\zeta)/d$. The required disk lies in the square after this change of variables, and $t=e/d$. For $d\ge Ae$ with $A$ a sufficiently large absolute constant, the part of $E$ in the corresponding band lies in $z_0+dK$. Its content is $O(e)$ by scaling. Summing over $O(\log(1/e))$ bands and covering the two remaining end rectangles at cost $O(e)$ proves the estimate. If $e=0$ then $E$ is empty.
\end{proof}

\paragraph{Acknowledgment of AI assistance.}
Claude and ChatGPT were used extensively in developing the arguments, drafting the text, checking the proofs and searching the literature. The manuscript is primarily AI-generated.

\end{document}